\pdfoutput=1
\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.08in,headheight=15pt,headsep=17pt,footskip=28pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools,bm,mathrsfs}
\usepackage{enumitem,booktabs,array,tabularx,graphicx}
\usepackage{xcolor,fancyhdr}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,shapes.misc,calc}
\definecolor{ink}{HTML}{153C55}
\tikzset{proof figure/.style={font=\footnotesize,line width=.55pt,
    line cap=round,line join=round,>={Stealth[length=1.9mm,width=1.4mm]}},
    signal/.style={draw=ink,line width=1.2pt},
    guide/.style={draw=black!55,densely dashed},
    dimline/.style={<->,draw=black!75}}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,bookmarksnumbered=true]{hyperref}
\usepackage{bookmark}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}

\newcommand{\E}{\mathbb{E}}

\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Ad}{\operatorname{Ad}}
\newcommand{\SU}{\mathrm{SU}}

\makeatletter\g@addto@macro\bfseries{\boldmath}\makeatother
\setlist{topsep=5pt,itemsep=3pt,parsep=2pt}
\allowdisplaybreaks[2]
\hypersetup{pdftitle={The Low-Energy Spectrum of Four-Dimensional SU(2) Yang--Mills Theory at Weak Coupling},pdfauthor={Yan Ru Pei},pdfkeywords={Wilson action, spectral counting, Yang--Mills theory, electric flux, finite volume}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{#1}}}
\newcommand{\W}{\mathcal W}
\newcommand{\K}{\mathcal K}
\newcommand{\D}{\mathcal D}
\newcommand{\A}{\mathcal A}
\newcommand{\I}{\mathcal I}
\newcommand{\Q}{\mathcal Q}
\newcommand{\cG}{\mathcal G}
\newcommand{\cH}{\mathcal H}
\newcommand{\ii}{\mathbf i}
\newcommand{\jj}{\mathbf j}

\newcommand{\eps}{\varepsilon}
\newcommand{\depositdoi}{10.5281/zenodo.25905847}
\title{\vspace{-2.3em}\LARGE\bfseries The Low-Energy Spectrum of Four-Dimensional\\[3pt]
 $\SU(2)$ Yang--Mills Theory at Weak Coupling}
\author{Yan Ru Pei\\[2pt]\small\href{mailto:yanrpei@gmail.com}{\texttt{yanrpei@gmail.com}}}
\date{\small January 2027\ifx\depositdoi\empty\else\quad$\cdot$\quad\doi{\depositdoi}\fi}
\begin{document}
\maketitle
\begin{abstract}
We count low-energy states of four-dimensional $\SU(2)$ Wilson lattice gauge theory on a periodic spatial cube at weak coupling. Below the first nonzero momentum threshold, the count grows as the nine-halves power of the scaled energy, with an explicit logarithmic enhancement. Above it, each free-gluon occupation contributes a translated copy of the same law. Each of the eight electric flux sectors carries one eighth of the limiting measure. The estimates hold as the side length grows up to a small power of the inverse bare coupling. For a possibly smaller power and fixed rational aspect ratio, doubling the box at integral periods strictly decreases the vacuum-normalized thermal trace. We compute the leading decrease, of order the inverse square of the side length.
\end{abstract}

\section{Counting states in a periodic box}\label{intro}

How many states fit below the first momentum of a box? For a free massless
field with the constant mode removed, the vacuum is the only one. In
four-dimensional $\SU(2)$ gauge theory with periodic boundary conditions,
a growing number of levels fit into this interval. The constant modes
produce an entire distribution. The nonzero momenta determine where
translated copies of that distribution start.

Take a cubic spatial lattice of side $n$ with periodic boundary
conditions. Use probability Haar measure, lattice spacing one and the
Wilson weight
\[
  \exp(-b S),\qquad
  S=\sum_{\square}\left(1-\tfrac12\Re\Tr U_\square\right),
\]
with one term per unoriented plaquette. Let $E_0\le E_1\le\cdots$ be
minus the logarithms of the positive eigenvalues of the gauge-invariant
one-step transfer operator, counted with multiplicity. Write
$\delta_j=E_j-E_0$. Introduce
\begin{equation}\label{scales}
 p=\frac92,\qquad C_*=\frac{\pi^4}{(2\pi)^{9/2}},\qquad
 \W(b,A)=b^{3/2}A^{-p}\log(b/A^3).
\end{equation}
The multiset $\D$ contains one number
\[
 d=\sum_{k\in\Z^3\setminus\{0\}}\sum_{\alpha=1}^6
             2\pi |k|\,m_{k,\alpha}
\]
per finitely supported array of nonnegative integers. The empty
occupation contributes zero. All lengths and norms of momentum vectors
are Euclidean.

\begin{theorem}[Counting law]\label{count}
There is an absolute $\kappa>0$ with the following property.
Let $b,n\to\infty$ with $n\le b^\kappa$ and let $1\le A\le b^\kappa$
converge to $A_0\in[1,\infty]$. For every $x>0$,
\begin{equation}\label{counting}
 \frac{\#\{j:An\delta_j\le x\}}{\W(b,A)}
 \ \longrightarrow\
 \frac{C_*}{\Gamma(p+1)}\sum_{d\in\D}(x-A_0d)_+^p .
\end{equation}
For $A_0=\infty$ the sum means $x^p$. In each electric flux sector
the limit is one eighth of the displayed value, using the same $E_0$.
\end{theorem}

For instance, at $A=1$ and $0<x\le 2\pi$, the number of levels up to
$x/n$ is asymptotic to
$C_* x^{9/2} b^{3/2}\log b/\Gamma(11/2)$. Just above $2\pi$,
there are 36 new terms, six for each of the six shortest lattice
vectors. This is a statement about the cumulative spectrum. It does
not assign a free-field label to any individual eigenvector.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[proof figure,x=5.25cm,y=.078cm]
\draw[->] (-.14,0)--(2.16,0) node[right] {$d/(2\pi)$};
\draw[->] (-.14,0)--(-.14,84) node[above right] {multiplicity};
\foreach \x/\w/\lab in {0/1/0,1/36/1,1.414214/72/{\sqrt2},1.732051/48/{\sqrt3}}{
 \draw[signal,line width=2pt] (\x,0)--(\x,\w);
 \fill[ink] (\x,\w) circle(2pt);
 \node[above,fill=white,inner sep=1pt] at (\x,{\w+2}) {$\w$};
 \node[below] at (\x,0) {$\lab$};}
\draw[guide] (2,0)--(2,75);
\node[below] at (2,0) {$2$};
\draw[dimline] (.05,22)--(.95,22);
\node[above] at (.5,22) {only the empty occupation};
\end{tikzpicture}
\caption{Thresholds below $4\pi$ for $A_0=1$. Each point of weight $w$
adds $w(x-d)_+^{9/2}$ to the sum in \eqref{counting}. Two-particle
occupations first enter at the dashed line.}\label{thresholds}
\end{figure}

The electric sectors are the simultaneous eigenspaces for the three
commuting operations that change the signs of all spatial links
crossing one coordinate seam. A vector of charge $e\in(\Z/2)^3$
has eigenvalue $(-1)^{e\cdot k}$ under the product of flips specified
by $k$. Write $h(t,n)=\sum_j e^{-t\delta_j}$ and
\[
 P(a)=\prod_{k\in\Z^3\setminus\{0\}}(1-e^{-2\pi a|k|})^{-6}.
\]

\begin{theorem}[Thermal trace]\label{thermal}
In the same joint limit, for each fixed $a_0>0$, uniformly on
$a_0\le a\le b^\kappa$,
\begin{equation}\label{hformula}
 h(an,n)=(1+o(1))\, C_* \W(b,a)P(a).
\end{equation}
Each sector has the same asymptotic with $C_*/8$ in place of $C_*$.
Deleting any fixed number of levels preserves these equivalents.
\end{theorem}

\subsection{The sign under doubling}

The two boxes of sides $n$ and $2n$ have the same leading answer
in \eqref{hformula} at equal aspect ratio and coupling. To distinguish
them requires greater precision than a relative error of order
$1/\log b$. Put $H_g(t,n)=\sum_{j\ge g}e^{-t\delta_j}$.
For a spatial triple $s$ write $F(t,s)=\log Z_b(t,s)$ for the
periodic Wilson partition function in four dimensions, and define
\[
 D(t,s)=2F(t,s)-F(2t,s),\qquad
 \Delta(n)=16F(n,n\mathbf1)-F(2n,2n\mathbf1),
\]
where $\mathbf1=(1,1,1)$. In particular $D$ is the order-two
R\'enyi entropy of the Gibbs state. For $a>0$ and
$\ell=(\ell_1,\ell_2,\ell_3)>0$, set
\begin{align}
 p_k&=(2\pi k_i/\ell_i)_{i=1}^3,\qquad
 c(q)=\frac{|q|^4+\sum_i q_i^4}{24|q|},\notag\\
 B(a,\ell)&=6a\sum_{k\in\Z^3\setminus\{0\}}
 \frac{c(p_k)}{e^{a|p_k|}-1},\qquad
 J(a,\ell)=2B(a,\ell)-B(2a,\ell).\label{B}
\end{align}
Both $B$ and $J$ are strictly positive.

\begin{theorem}[Strict decrease]\label{strict}
Fix positive rational $a,\ell_i$ and an integer $g\ge0$.
Take $b,n\to\infty$, with $n\le b^{\kappa_1}$ for an absolute
$\kappa_1>0$ and all indicated lengths integral. At the same $b$,
\begin{align}
 \log\frac{H_g(an,n)}{H_g(2an,2n)}
   &=\frac{3}{4n^2}B(a,\mathbf1)+o(n^{-2}),\label{tail}\\
 D(an,n\ell)-D(2an,2n\ell)
   &=\frac{3}{4n^2}J(a,\ell)+o(n^{-2}),\label{ent}\\
 \Delta(n)-\Delta(2n)
   &=\frac{3}{4n^2}\sum_{j=0}^3 2^{3-j}J(1,\ell^{(j)})
     +o(n^{-2}),\label{box}
\end{align}
where $\ell^{(j)}$ has $j$ entries two and the others one.
Moreover, differentiating at fixed lattice sizes,
\begin{equation}\label{plaq}
 b\partial_b\Delta(n)=96n^4 b(e_{2n}-e_n)
       =\frac{45}{2}+O(1/\log b),
\end{equation}
where $e_n$ is the mean action per plaquette on the $n^4$ torus.
\end{theorem}

The decrease in \eqref{tail} persists after removing the first eight
levels. Its sum over admissible successive doublings from $n$ is
$O(n^{-2})$. In this range the thermal trace remains large even as
it decreases strictly.

\subsection{Setting and prior work}

The spatial torus and weak coupling have long served as a way to
calculate individual low levels of Yang--Mills theory
\cite{Luscher,vanBaal}. Here we keep the Wilson lattice, take the
bare coupling weak and count a diverging number of levels. The side
$n$ grows at most as a small power of $b$. A continuum limit at fixed
physical volume, as in the small-box problem of \cite{Pei}, involves
a different relation between the cutoff and the coupling.

The marginal behavior of four-dimensional $\SU(2)$ zero modes is
discussed by Asano and Nishimura \cite{AN}. Related convergence
questions for reduced Yang--Mills integrals were studied in
\cite{KS,AW}. For a fixed lattice, Canli \cite[Theorem~3]{Box}
obtains the $\frac32\log b+\log\log b$ growth of the pressure.
The plaquette identity and fixed-$n$ slope in \eqref{plaq} are due
to Canli \cite[Eq.~(1.1)]{Obs}, \cite[Theorem~1]{Sign}, who gives
further terms at fixed $n$. See also \cite{Zeros}. Our estimate is
uniform on growing cubes.

Bhattacharjee et al.\ \cite[Propositions 20.130--20.132]{BB}
study the four holonomies, fixed-box trace growth and suppression of
temporal twists. See also their Propositions 20.151 and 20.153 on
counts and oscillator products. R\'emondi\`ere gives the one-twist
Gaussian calculation in \cite[\S8.3, Eq.~(31)]{Perm}, and uses
finite-rank tests and the decomposition of $\Delta$ into four
entropies in \cite[Proposition~4.1]{Two}. Ciampolillo
\cite[\S2.2]{Cia} extracts spectral information from thermal products
in three dimensions with a magnetic twist. In the periodic problem
here, the singular family of flat connections contributes at leading
order. We retain its normalization and its dependence on the lengths
throughout the calculation.

\subsection{Proof roadmap}

The key estimate is a formula for $Z_b$ with two explicit integrals.
For the count, we add their logarithmic parts. For the sign, we
compare the integrals themselves before estimating either remainder.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[proof figure,
 box/.style={draw,rounded corners=2pt,align=center,minimum height=9mm,
 text width=4.75cm,inner sep=3pt},
 endbox/.style={box,draw=ink,fill=ink!6,line width=.95pt},
 arr/.style={->,draw=black!80,line width=.7pt}]
\node[box,text width=7cm] (s) at (0,0) {Flat connections and gauge slices \quad \S\ref{charts}};
\node[box,text width=7cm] (z) at (0,-1.4) {Two integrals for the partition function \quad \S\ref{match}};
\node[box] (l) at (-2.95,-3) {Long time periods \quad \S\ref{long}\\ shifted determinants and twists};
\node[box] (r) at (2.95,-3) {Fixed shape \quad \S\ref{doubling}\\ cancellation on folding the grid};
\node[endbox] (t) at (-2.95,-4.75) {Thermal trace \quad Theorem~\ref{thermal}\\ vacuum subtraction in \S\ref{vacuum}};
\node[box] (b) at (2.95,-4.75) {Lattice dispersion \quad \S\ref{doubling}\\ first correction to the frequencies};
\node[endbox] (c) at (-2.95,-6.55) {Counting law \quad Theorem~\ref{count}\\ Laplace inversion in \S\ref{vacuum}};
\node[endbox] (d) at (2.95,-6.55) {Strict decrease \quad Theorem~\ref{strict}\\ trace and entropy differences};
\draw[arr] (s)--(z);
\draw[arr] (z.south) -- ++(0,-.22) -| (l);
\draw[arr] (z.south) -- ++(0,-.22) -| (r);
\draw[arr] (l)--(t);\draw[arr] (t)--(c);\draw[arr] (b)--(d);
\draw[arr] (r.east) -- ++(.3,0) |- (d.east);
\draw[arr] (t.east) -- ++(.28,0) |- ([yshift=2pt]d.west);
\end{tikzpicture}
\caption{The left branch fixes the vacuum energy with enough precision
for both conclusions. The right branch isolates the contribution of
the lattice dispersion by cancelling the singular integrals.}
\end{figure}

\section{Flat connections and gauge slices}\label{charts}

Write $m=(m_0,\ldots,m_3)$ for the four periods, $M=\max m_\mu$,
$V=\prod m_\mu$, and $\Q_m$ for the grid $q_\mu=2\pi k_\mu/m_\mu$
modulo $2\pi$. All periods are at least two. Use unit quaternions,
with $\Re U=\Tr U/2$, Lie algebra $\operatorname{Im}\mathbb H=\R^3$
and $[X,Y]=2X\times Y$. Thus
$S=\frac12\sum_\square|1-U_\square|^2$. We also use signed
plaquettes, replacing $U_\square$ by $z_{\mu\nu}U_\square$ when
the plaquette crosses both seams of the $\mu\nu$ plane. Besides
the periodic case we need $z_{0i}=(-1)^{k_i}$, $z_{ij}=1$ for
$1\le i<j\le3$, $k\ne0$ in $(\Z/2)^3$. Denote the resulting
partition function by $Z_b^k$. Below, $P_\square$ includes any sign.

\subsection{Reduction to four holonomies}

Suppose $\max|1-P_\square|\le r$. Let $H_\mu$ denote the four
straight holonomies from the origin. A gauge transformation brings
each link within $CM^2r$ of the field equal to $H_\mu$ on the
$\mu$-seam and one elsewhere. In particular,
\begin{equation}\label{seam}
 |H_\mu H_\nu-z_{\mu\nu}H_\nu H_\mu|\le CM^2r.
\end{equation}
Indeed, fix to one the non-wrapping $\mu$-links at sites whose
coordinates of index less than $\mu$ vanish. These form a spanning
tree. For a non-wrapping $\mu$-link, decrease the first positive
earlier coordinate. The two transverse links of the corresponding
plaquette belong to the tree, so each step costs at most $r$.
This gives $3Mr$ for such links. Moving a seam link back to the axis
now costs at most $r+6Mr$ per step. The corner plaquettes give
\eqref{seam}.

In the periodic case put $\tau=\sum_\mu|\operatorname{Im}H_\mu|^2$.
When $\tau>0$, choose the direction of the longest imaginary part.
All perpendicular components have length at most $CM^2r/\sqrt\tau$
by the cross product formula. Projection onto the corresponding
complex line followed by normalization and a common rotation gives
holonomies $e^{\ii\theta_\mu}$ to that accuracy, where $\ii,\jj$
are standard quaternion units. This seam field is gauge equivalent
to the constant field $U^\theta_\mu=e^{\ii t_\mu}$, $t_\mu=\theta_\mu/m_\mu$,
by the gauge $e^{-\ii x\cdot t}$.

For a temporal twist let $\alpha=(1,0,0,0)$ and $\gamma=(0,k)$.
An anticommuting pair in \eqref{seam} has real parts $O(M^2r)$
by taking real parts after conjugation, and its imaginary vectors
have inner product $O(M^2r)$. Rotate this pair to within $CM^2r$
of $\ii,\jj$. Conjugations by $\ii,\jj$ have four distinct joint
sign patterns on $1,\ii,\jj,\ii\jj$. Thus each holonomy is within
$CM^2r$ of $\pm\ii^{\alpha_\mu}\jj^{\gamma_\mu}$. We need only
the resulting bounded number of flat fields.

\subsection{Linearization}

For a flat field $\bar U$ (all $P_\square=1$), write
$U=e^A\bar U$. Use counting $\ell^2$ norms on sites, links and
plaquettes. The gauge differential $d$ and the curl $D_1$ are
\[
 (d\psi)_\mu(x)=\Ad(\bar U_\mu(x))\psi(x+\hat\mu)-\psi(x),
 \qquad (D_1 A)_{\mu\nu}=d_\mu A_\nu-d_\nu A_\mu .
\]
The adjoint transports commute. On the covering lattice parallel
transport removes the links and leaves boundary phases given by
the adjoint holonomies. Their complex eigenlines give momentum grids
$\Q_m+s$, with the following shifts (division by $m$ is componentwise).
\[
\begin{array}{c|c}
\bar U&\text{three shifts}\\ \hline
1&0,0,0\\
U^\theta&0,\,2t,\,-2t\\
\text{temporal twist}&\pi\alpha/m,\,\pi\gamma/m,\,\pi(\alpha+\gamma)/m
\end{array}
\]
In these coordinates $d$ is multiplication by $\zeta_\mu=e^{iq_\mu}-1$
and $D_1$ is exterior multiplication by $\zeta$. Put
\[
 \lambda(q)=|\zeta|^2=4\sum_\mu\sin^2(q_\mu/2),\qquad
 \mathfrak h=\ker d,\quad \mathcal S=\ker d^*,\quad
 \cH=\mathcal S\cap\ker D_1,\quad N=\mathcal S\ominus\cH .
\]
Then $D_1^*D_1+dd^*=\lambda$ on each fiber. The nonzero modes
contribute one longitudinal and three transverse directions. Hence
\begin{equation}\label{det}
 \frac{\det'(d^*d)^{1/2}}{\det(D_1^*D_1|_N)^{1/2}}
   =\prod_{\text{three grids}}\prod_{q\ne0}\lambda(q)^{-1},
\end{equation}
where a prime omits the kernel. Complexifying a real operator
preserves its determinant.

\subsection{A slice at one flat field}

Let $0<\sigma\le1$ bound $\sqrt\lambda$ from below at all nonzero
frequencies, including those of the ordinary scalar grid. Set
$\rho=c_0\sigma^2$ for a small absolute $c_0$. Every $e^{A'}\bar U$
with $\|A'\|\le\rho$ is gauge equivalent to $e^A\bar U$ with
$A\in\mathcal S$ and $\|A\|\le2\|A'\|/\sigma$. Within the slice
$\|A\|<\rho$, the only identifications come from the stabilizer $K$
of $\bar U$. On its gauge saturation, integration of invariant
functions uses the measure
\begin{equation}\label{jac}
 (2\pi^2)^{-3V}\frac{\det'(d^*d)^{1/2}}{\operatorname{vol}K}
 \exp\big(O(V\|A\|_\infty/\sigma)\big)\,dA
\end{equation}
on the slice. Volumes use the site metric and count points for
discrete groups.

To prove these facts use the site chart
$e(\psi)=\sqrt{1-|\psi|^2}+\psi$, $\psi\perp\mathfrak h$.
The logarithmic coordinates relative to $\bar U$ of
$e(\psi)\cdot(e^A\bar U)$ have derivative $A-d\psi$ at zero,
where $g\cdot U$ acts by $g(x)U_\mu(x)g(x+\hat\mu)^{-1}$.
The inverse derivative has norm at most $1/\sigma$. On a ball
of radius $c\sigma$ the derivative varies by at most $\sigma/2$
for small $c$, by linkwise smoothness and bounded incidence.
Subtracting the linear inverse applied to the residual is a contraction
on this ball for targets of norm at most $c\sigma^2/2$.
This proves existence and local uniqueness.

If $g$ relates two slice fields of norm at most $\rho$, the gauge
equation gives $\|dg\|\le2\rho$ on quaternion-valued sites.
The kernel here is $\R\oplus\mathfrak h$ and its members have
constant pointwise length. Orthogonal projection followed by
normalization places $g$ within $4\rho/\sigma$ of $K$. At a closest
$h\in K$, $gh^{-1}=e(\psi)$ with $\psi\perp\mathfrak h$ by
stationarity. Local uniqueness applied after conjugation by $h$
gives $\psi=0$.

Finally use local sections of the gauge group $\cG$ over $\cG/K$,
horizontal at the point of differentiation. In right trivialization
the derivative is
$E_A\dot A-d_U\psi$, where $E_A=\int_0^1\Ad(e^{sA})\,ds$.
Its difference from the central derivative has norm
$O(\|A\|_\infty)$. Composing with the linear inverse bounds the
logarithmic Jacobian error by $O(V\|A\|_\infty/\sigma)$ in
dimension $12V$. At zero the Jacobian is $\det'(d^*d)^{1/2}$.
Multiplying the normalized link volume factor $(2\pi^2)^{-4V}$
by $\operatorname{vol}(\cG/K)=(2\pi^2)^V/\operatorname{vol}K$
proves \eqref{jac}.

\subsection{A moving slice}

Fix $\eps=1/100$, $h_0=b^{-\eps}$, and take
\[
 |\theta_\mu|<2\pi/3,\quad \sum_\mu\sin^2\theta_\mu>h_0^2/4,\qquad
 \sigma=2h_0/(\pi M).
\]
Here $d=d_\theta$, $\mathfrak h$ consists of constant multiples of
$\ii$, and $\cH$ consists of the four constant neutral link fields.
The lower bound on frequencies follows from
$\lambda(q+2t)\ge(16/\pi^2)\sum_\mu\sin^2\theta_\mu/m_\mu^2$
for $q\in\Q_m$. We use $e^w U^\theta$ with $w\in N_\theta$,
$\|w\|<\rho=c_0\sigma^2$. The moving version of \eqref{jac} is
\begin{equation}\label{moving}
 (2\pi^2)^{-3V}\frac{V}{4\pi\sqrt V}\det'(d_\theta^*d_\theta)^{1/2}
 \exp\big(O(V\|w\|/\sigma)\big)\,d\theta\,dw .
\end{equation}

Here are the coordinate details. For a perturbation $A$ of norm at
most $\rho$ solve
$e(\psi)\cdot(e^A U^\theta)=e^w U^{\theta'}$ with $t'=t+v$.
The link logarithm gives $w=A-d_\theta\psi-\ii v+R$, where $R$
vanishes to second order and is zero at $\psi=v=0$. Writing $\Pi_0$
for projection onto $\cH$ and $+$ for the inverse off the kernel,
the equations are
\begin{align*}
 \ii v&=\Pi_0(A+R),\\
 \psi&=(d_\theta^*d_\theta)^+
  \big[d_\theta^*(A+R)+(d_{\theta'}-d_\theta)^*w\big].
\end{align*}
Use the norm $\max(\|\psi\|,\sqrt V|v|/\sigma)$. On a ball of
radius $r_0$ the right hand side has Lipschitz constant
$C(\|A\|+r_0)/\sigma$. Indeed the two inverse operators with and
without $d_\theta^*$ cost $\sigma^{-1}$ and $\sigma^{-2}$, respectively,
and variation of the last difference of differentials costs at most
$2|\dot v|$. At zero the norm is at most $\|A\|/\sigma$. Taking
$r_0=c\sigma$ and $c_0$ small gives a unique solution there with
$\sqrt V|v|\le 2\|A\|$, $\|w\|\le C\|A\|/\sigma$. We apply
existence only where these estimates keep the angles inside the chart.

For uniqueness in the entire chart, a gauge relating two representatives
satisfies
\[
 \big\|g(x)-e^{\ii t'_\mu}g(x+\hat\mu)e^{-\ii t_\mu}\big\|_{\rm links}
 \le2\rho .
\]
On writing $g=u+z\jj$ with complex $u,z$, the two differences
have shifts $t'-t,t'+t$. Since $\|g\|=\sqrt V$, some singular
value is at most $2\rho/\sqrt V$. After conjugating the target by
$\jj$ if necessary, this occurs for the first shift. The angles
differ by less than $4\pi/3$ in each coordinate, so distance to
$2\pi\Z$ is at least half their absolute difference. It follows
that $|t'-t|\le 2\pi\rho/\sqrt V$. All other singular values are
at least $\sigma/2$ by comparison with shifts $0,2t$. Thus $g$
is within $C\rho/\sigma$ of the constant circle. Factoring out
its closest point gives a solution in the contraction ball with
initial field in $N_\theta$. The zero correction is already a
solution. This proves uniqueness modulo the constant circle and
the simultaneous reversal $\theta\mapsto-\theta$.

The two components of this normalizer have total volume $4\pi\sqrt V$.
The four angle derivatives have Jacobian $V^2/\prod m_\mu=V$.
To control the moving transverse subspace, differentiate its projector
$1-\Pi_0-d_\theta d_\theta^+$. The derivative of the range projector
is $(1-d_\theta d_\theta^+)\dot d_\theta d_\theta^+$ plus its adjoint,
of norm at most $4|\dot t|/\sigma$. Transporting $w$ orthogonally
by the commutator of the projector derivative with the projector
therefore costs $O(|\dot t|\|w\|/\sigma)$. At zero the three
derivative terms $\dot w,\ii\dot t,-d_\theta\psi$ are orthogonal.
This extra cost relative to their combined norm is $O(\|w\|/\sigma)$.
The determinant argument of \eqref{jac} now gives \eqref{moving}.

\section{Two integrals for the partition function}\label{match}

Consider $m=(T,n\ell_1,n\ell_2,n\ell_3)$, $a=T/n\ge a_0>0$,
with fixed positive $\ell_i$. Define
\begin{align*}
 D_0&=\prod_{q\in\Q_m\setminus\{0\}}\lambda(q)^{-3},\qquad
 R_m(s)=\frac{\prod_{q\in\Q_m\setminus\{0\}}\lambda(q)}
                   {\prod_{q\in\Q_m}\lambda(q+s)},\\
 \K_m(b)&=(2\pi^2)^{-3V}(2\pi/b)^{9(V-1)/2}b^{-3}V^{3/2}D_0,\qquad
 L_m(b)=\frac{Z_b(m)}{\pi^4\K_m(b)}.
\end{align*}
To compare nearby couplings $ub$, $1/2\le u\le2$, freeze the
boundary $h_0=b^{-\eps}$ at $b$. The two integrals are
\begin{align}
 \I_m(u)&=\int_{\sum m_\mu^2|x_\mu|^2\le h_0^2(ubV)^{1/2}}
 \exp\left(-\tfrac12\sum_{\mu<\nu}|[x_\mu,x_\nu]|^2\right)\,dx,
 \quad x\in(\R^3)^4,\label{I}\\
 \A_m&=\frac1V\int_{\substack{|\theta_\mu|\le\pi/2\\
                \sum\sin^2\theta_\mu\ge h_0^2}}
                  R_m(2\theta/m)^2\,d\theta.\label{A}
\end{align}

\begin{proposition}[Matched integrals]\label{matched}
For absolute $d_0,\eta>0$, if $M\le b^{d_0}$ then
\begin{equation}\label{exact}
 L_m(ub)=\frac{8}{\pi^6}\I_m(u)+\frac{32}{\pi^2}\A_m+O(b^{-\eta}).
\end{equation}
The constants in the estimates may depend on $a_0$ and $\ell$.
For $k\ne0$, with the three twist shifts $s_j$ of \S\ref{charts},
\begin{equation}\label{twist}
 Z_b^k(m)\le C(2\pi^2)^{-3V}(2\pi/b)^{9V/2} D_0
      \prod_{j=1}^3 R_m(s_j)+\exp(-b^{6d_0}/2).
\end{equation}
\end{proposition}

\subsection{Localization and the quadratic forms}

Set $r=b^{-1/2+3d_0}$. The discarded part with a plaquette chord
larger than $r$ is at most $e^{-ub r^2/2}$ by probability normalization.
Since $\lambda\le16$ and $V\le M^4$, $\K_m(ub)\ge e^{-CV\log b}$.
Thus the normalized error is smaller than every inverse power.
In what follows we use $O(b^{-\eta})$ with a possibly decreased positive
$\eta$. The choice of $d_0$ can be made last. All losses in local
estimates are fixed powers of $M$, including the dimension factor $V$,
and powers of $\log b$. We give the sizes before absorbing these losses.

At a flat field with $w\in N$,
\[
 S(e^w\bar U)=\tfrac12\|D_1w\|^2
       \big(1+O(\|w\|_\infty/\sigma)\big).
\]
Indeed the signed plaquette is a product of four exponentials
of transported link variables. The remainder after the linear term
is bounded by $C\|w\|_\infty$ times the sum of the four link norms,
and $\|w\|\le\|D_1w\|/\sigma$. At $\bar U=1$ write $A=y+w$
with $y$ constant, $w\in N$. Then
\begin{equation}\label{quadratic}
 2S(e^{y+w})=\left(V\sum_{\mu<\nu}|[y_\mu,y_\nu]|^2
   +\|D_1w\|^2\right)\big(1+O(M(|y|+\|w\|_\infty))\big).
\end{equation}
To see this, keep the constant plaquette $\Gamma_{\mu\nu}$
of $e^y$ exactly. The error in
$P_\square-\Gamma_{\mu\nu}-(D_1w)_\square$ is bounded by
$C(|y|+\|w\|_\infty)$ times the sum of the four perturbation norms.
The constant term $\Gamma_{\mu\nu}-1$ is orthogonal to $D_1w$
by summation. Its norm equals $|[y_\mu,y_\nu]|$ times the two
factors $\sin|y_i|/|y_i|$, $i=\mu,\nu$.

For the upper and lower Gaussian comparisons, changing a quadratic
coefficient by a relative $\xi$ costs $\exp(O(V|\xi|))$ in the
integral. Under either Gaussian on $N$ with precision comparable
to $b D_1^*D_1$, except on probability $CV e^{-c\log^2 b}$,
\begin{equation}\label{good}
 \|w\|_\infty\le\sigma^{-1}b^{-1/2}\log b,\qquad
 \|D_1w\|_\infty\le r/4 .
\end{equation}
The link variances are at most $C/(b\sigma^2)$ componentwise.
For the curls the bound is $C/b$ because the operator
$D_1(D_1^*D_1|_N)^{-1}D_1^*$ on plaquettes is a projection.

For a nontrivial temporal twist the seam argument puts the field
within $CM^4r$ in norm of one of the finitely many flat fields.
Here $\sigma=2/M$, the stabilizer is $\{\pm1\}$ and the slice
has dimension $9V$ with no harmonic modes. The fixed slice gives
$\|w\|\le CM^5r<\rho$. The upper Gaussian comparison,
\eqref{jac} and \eqref{det} give \eqref{twist}, allowing overlaps.

\subsection{The two periodic regions}

The sixteen seam flips in four dimensions preserve the action and
change the four signs of $\Re H_\mu$ independently. Work in the
chamber where all are positive, ignoring the null boundaries.

\paragraph{Near the center, $\tau\le h_0^2$.}
The seam estimate and the fixed slice at one with
$\sigma=\min(1,4/M)$ give $\|A\|\le CM^3 h_0<\rho$.
The bound $S\le3Vr^2$ and \eqref{quadratic} then give
$\|w\|\le CM^3r$. Thus
$H_\mu=e^{m_\mu y_\mu}+O(M\|w\|_\infty)$ in this gauge.
Since $M|y|=o(1)$, the domain is bounded above by
$\sum m_\mu^2|y_\mu|^2\le h_0^2(1+O(b^{-\eta}))$.
Conversely, shrinking the squared radius by a factor $1-b^{-1/4}$
and imposing \eqref{good} and $|[y_\mu,y_\nu]|\le r/4$ gives a
subset of the required domain. For this direction use
$|\sin t|\le|t|$ in the holonomies and the pointwise error preceding
\eqref{good} for the chords. Excluded commutators cost at most a
polynomial times $e^{-cbVr^2}$ in the constant integral.

The constant stabilizer has volume $2\pi^2 V^{3/2}$. The link
Lebesgue measure decomposes as $V^6\,dy\,dw$ and $\dim N=9(V-1)$.
Integrate $w$ by \eqref{det} and scale $x=(ubV)^{1/4}y$. After
division by $\pi^4\K_m(ub)$ and multiplication by 16 the coefficient
of \eqref{I} is $16/(2\pi^2\pi^4)=8/\pi^6$. A relative power error
in the quartic coefficient can also be incorporated by rescaling
$x$, at the cost of a relative power error in the radius and
prefactor.

\paragraph{Away from the center, $\tau>h_0^2$.}
The seam estimate places the field within $CM^4r/h_0$ in norm
of some $U^\theta$. The angles lie within $O(M^2r/h_0)$ of
$[-\pi/2,\pi/2]$ and $\sum\sin^2\theta_\mu\ge h_0^2-O(M^2r/h_0)$.
In the moving slice, the angle change is $O(M^5r/h_0)$ and
$\|w\|\le CM^5r/h_0^2<\rho$. In particular the final holonomy
real parts differ from $\cos\theta_\mu$ at the final angles by
at most $CM^6r/h_0^2=o(b^{-1/4})$. Enlarging the faces and
lowering the squared sine threshold in \eqref{A} by $b^{-1/4}$
gives an upper domain. The reverse changes together with
\eqref{good} give a lower domain, by the same chord and holonomy
bounds. The transverse dimension is $9V-3$, so \eqref{moving}
and \eqref{det} give, per chamber, the factor
\[
 (2\pi^2)^{-3V}\frac{\sqrt V}{4\pi}
 (2\pi/(ub))^{(9V-3)/2} D_0\int R_m(2\theta/m)^2\,d\theta .
\]
Division and summation give $32/\pi^2$ times \eqref{A}.

The largest relative errors from the two Jacobians are bounded by
$CVM^4h_0$ and $CVM^6r/h_0^3$, respectively. The quadratic
comparisons with the dimension factor obey the same bounds.
It remains to control the perturbed domains and the sizes of the
two integrals. We do so next.

\subsection{The constant integral}

View $x$ as a real $3\times4$ matrix with ordered singular values
$y\ge s\ge t\ge0$. The exponent in \eqref{I} is
$-2(y^2s^2+y^2t^2+s^2t^2)$ by the sum of squared minors. Integrating
out the orthogonal factors gives density
\[
 32\pi^6(y^2-s^2)(y^2-t^2)(s^2-t^2)yst\,dy\,ds\,dt.
\]
Indeed, at a diagonal matrix the two infinitesimal rotations of each
pair of axes have Jacobian the difference of squared singular values.
Rotations into the fourth column give $yst$. For the normalization
integrate $e^{-|x|^2/2}$, of integral $(2\pi)^6$. With $z_i$ the
three squared singular values divided by two, the integral of
$e^{-\sum z_i}\prod_{i<j}(z_i-z_j)$ on the ordered cone is $1/4$,
directly by the variables $z_1-z_2,z_2-z_3,z_3$. The substitution
also supplies a factor eight.

For $y\ge1$ put $s=v/y$, $t=w/y$. Apart from $32\pi^6\,dy/y$,
the density with the weight becomes
\[
 (1-v^2/y^4)(1-w^2/y^4)(v^2-w^2)vw
 e^{-2(v^2+w^2)-2v^2w^2/y^4}\,dv\,dw,\qquad 0<w<v<y^2 .
\]
Its integral is $1/64+O(y^{-4})$ by Gaussian domination and the
substitution $v^2-w^2,w^2$ in the limiting integral. Since
$y\le|x|\le\sqrt3 y$, the integral over a ball of radius $X\ge1$
is $(\pi^6/2)\log X+O(1)$.

Take $X=h_0(ubV)^{1/4}/T$. The ellipsoid in \eqref{I} contains
a ball of radius $cX$. For its longest singular direction, with
unit right vector $\nu$ uniform up to sign on $S^3$, it requires
$y|\nu_0|\le X$. The extra logarithmic length is bounded in mean
since $\E|\log|\nu_0||<\infty$. Thus uniformly
\begin{equation}\label{inner}
 \I_m(u)=\frac{\pi^6}{2}
 \big((1/4-\eps)\log b-\tfrac34\log a\big)+O(1).
\end{equation}
Here and below $d_0$ is small enough that $X$ tends to infinity.

For precision at the boundary, a relative change $\xi$ of the
radius of a ball of radius $Y\ge1$ costs $O(|\xi|)+O(e^{-cY^4})$
for $|\xi|\le1/2$. In the preceding variables
$|x|^2=y^2+(v^2+w^2)/y^2$. Its logarithmic radial derivative
$d\log|x|/d\log y$ is at least $1/3$ when $v^2+w^2\le y^4/2$,
and the complement on this annulus has a Gaussian tail.
For the ellipsoid write $x'_\mu=(m_\mu/M)x_\mu$. Each column
has three real components, so $dx=(M^4/V)^3\,dx'$.
The potential expressed in $x'$ dominates the original potential
evaluated at $x'$, since every commutator gains a factor
$M^2/(m_\mu m_\nu)\ge1$. The ball radius is now
$h_0(ubV)^{1/4}/M$. Thus the annular estimate costs at most
$M^{12}$, which still gives $O(b^{-\eta})$ after decreasing
$d_0,\eta$ if necessary. For example the loss $M^8h_0$ stays
power small even with this extra factor when $20d_0<\eps$.
For fixed shape the volume cost is bounded, giving also
\begin{equation}\label{lip}
 |\I_m(u)-\I_m(1)|\le C|u-1|+O(b^{-\eta}).
\end{equation}

\section{Shifted determinants on long tori}\label{long}

\begin{lemma}\label{shift}
For $s=2\theta/m\ne0$, $|\theta_\mu|\le1.6$, put $z=T|s|$. Uniformly
in the shapes of Proposition~\ref{matched},
\[
 R_m(s)=|s|^{-2}(1+O(z^2))\quad (z\le1),\qquad
 R_m(s)\le C T^2 e^{-cz}\quad(z\ge1).
\]
\end{lemma}
\begin{proof}
Write $\Theta_s(t)=\sum_{q\in\Q_m}e^{-t\lambda(q+s)}$ and
$D_t=\Theta_0(t)-\Theta_s(t)$. The Fourier coefficients of
$e^{-t\lambda}$ are nonnegative, so $D_t\ge0$. Integrating
differences of exponentials gives
\begin{equation}\label{frullani}
 -\log R_m(s)=-2\log T+
 \int_0^\infty(e^{-t/T^2}-1+D_t)\,\frac{dt}{t}.
\end{equation}
For $t\ge T^2$, all nonzero-index terms of either sum total at
most $Ce^{-ct/T^2}$. Indeed the distance modulo $2\pi$ of each
nonzero centered coordinate after the shift is bounded below by a
fixed fraction of its original distance, since $1.6<\pi$.
The shifted zero term is at most $e^{-ct|s|^2}$. For $z\ge1$ this
bounds the integral below by $-C$, using $D_t\ge0$ below $T^2$.

To gain a linear term in $z$, take $L$ large and fixed and assume
$z\ge2L$. On $L^2/|s|^2\le t\le2L^2/|s|^2$ we have
$c'n^2\le t\le T^2$ since $|s|\le C/n$. Temporal frequencies
alone give $\Theta_0(t)\ge cT/\sqrt t$. The closest shifted
frequency has distance at least $c|s|$ from zero. Hence
$\Theta_s(t)\le e^{-cL^2}\Theta_s(t/2)\le C e^{-cL^2}T/\sqrt t$
by the product of one-dimensional Gaussian sums. Integrating $D_t$
on this interval gives at least $cz$. This proves the second bound.

For $z\le1$ remove the shifted zero term. The integral giving
$-\log(R_m(s)\lambda(s))$ has integrand
$D_t-1+e^{-t\lambda(s)}$ against $dt/t$. If $p_t(j)$ is the
$j$th Fourier coefficient of $e^{-2t(1-\cos q)}$, grid summation gives
\[
 0\le D_t\le C |s|^2 V \sum_{k\in\Z^4\setminus\{0\}}
 |mk|^2\prod_\mu p_t(m_\mu k_\mu).
\]
Here $mk$ is componentwise multiplication. For $t\ge1$,
$p_t(j)\le Ct^{-1/2}e^{-|j|/\sqrt t}$ by shifting the Fourier
contour by $1/\sqrt t$ in the decaying direction and estimating
the remaining Gaussian integral. For $t\le1$ the exponential
series gives $p_t(j)\le t^{|j|}/|j|!$ (bound the second factorial
by $|j|!$ and sum the remaining series).
Using $|mk|\ge cn|k|$, the bound on $D_t$ is at most
$C|s|^2 V n^2 t^{-2} e^{-cn/\sqrt t}$ on $[1,n^2]$
and $C|s|^2 V t e^{-cn}$ below one, absorbing polynomial factors.
Including the zero-term correction gives an integral up to $n^2$
of order $|s|^2(V/n^2+n^2)=O(z^2)$.

Between $n^2$ and $T^2$, when present, Taylor expansion and inversion
symmetry bound $D_t$ by $Ct|s|^2(1+T/\sqrt t)$. Indeed each second
derivative is bounded by $Ct e^{-t\lambda/2}$ at the intermediate
frequency, and we sum on the shifted grid. Above $\max(n^2,T^2)$
apply Taylor expansion to the nonzero indices alone, gaining the
factor $e^{-ct/T^2}$. The resulting integrals are $O(z^2)$.
Use $\lambda(s)=|s|^2(1+O(|s|^2))$ to finish.
\end{proof}

\subsection{The outer logarithm and the twist ratio}

Set $y=T\theta/m$ in \eqref{A}. The measure $d\theta/V$ becomes
$dy/T^4$. Outside a small fixed ball the integral is bounded by
Lemma~\ref{shift}. Inside, the integrand including measure is
\[
 (1+O(|y|^2))\,\frac{dy}{16|y|^4}.
\]
The domain excludes $|y|<ch_0$ and includes the part of the small
ball with $|y_0|\ge Ch_0$. The latter condition loses a bounded
amount in the logarithmic integral, again by integrability of
$\log|\nu_0|$ on $S^3$. It follows that
\begin{equation}\label{outer}
 \A_m=\frac{2\pi^2}{16}\eps\log b+O(1).
\end{equation}
Moreover $R_m(2\theta/m)^2/V\le CM^4|\theta|^{-4}$
also on the enlarged domain. A change of $b^{-1/4}$ in the faces
and the squared sine threshold thus costs
$O(M^4 b^{-1/4+2\eps})$, since the radial derivative of
$\sum\sin^2\theta_\mu$ near zero is comparable with $|\theta|$.
This completes Proposition~\ref{matched}. In particular all the
power losses can be accommodated simultaneously, since each
displayed error before absorbing powers of $M$ has a strictly
negative exponent at $d_0=0$ and $\log b$ costs arbitrarily little.

Combining \eqref{inner} and \eqref{outer} in \eqref{exact} yields
\begin{equation}\label{L}
 L_m(b)=\log(b/a^3)+O(1).
\end{equation}
The term $-3\log a$ comes from the time direction cutting off
the integral over constant modes. Each nonzero half-period shift
in \eqref{twist} satisfies $T|s_j|\ge c>0$. Therefore
\begin{equation}\label{zt}
 \frac{Z_b^k(m)}{Z_b(m)}
 \le C\frac{T^6}{b^{3/2}V^{3/2}\log(b/a^3)}
 \le C'\frac{a^{9/2}}{b^{3/2}\log(b/a^3)} .
\end{equation}

\section{Vacuum subtraction and spectral counting}\label{vacuum}

\subsection{The transfer and the temporal product}

For completeness, the transfer on invariant spatial wave functions
is multiplication by the square root of the spatial weight on either
side of the product of one-link convolutions with kernels
$e^{-b}e^{b\Re(uv^{-1})}$. The scalar $\Re(uv^{-1})$ is the
Euclidean quaternion inner product, so the exponential series gives
a positive semidefinite kernel. The operator is Hilbert--Schmidt
and its powers of order at least two are trace class. Its strictly
positive kernel gives a simple largest eigenvalue with positive
invariant eigenfunction (alternatively apply the absolute-value
inequality in the Rayleigh quotient). Temporal links perform
gauge averaging between successive spatial slices. The averages
commute with the transfer and compose to the invariant projection,
so for integral $T\ge2$ we have $Z_b(T,n\mathbf1)=\sum_j e^{-TE_j}$.
Closing the trace with a seam flip inserts the signs of $Z_b^k$
precisely on the time seam. The charge-$e$ trace is consequently
$2^{-3}\sum_k(-1)^{e\cdot k}Z_b^k$ with $Z_b^0=Z_b$.

For spatial grid momentum $q'$ define
\[
 \omega(q')=2\operatorname{arsinh}\!\sqrt{\sum_{i=1}^3\sin^2(q_i/2)},\qquad
 P_{n,\ell}(a)=\prod_{q'\ne0}(1-e^{-an\omega(q')})^{-6}.
\]
Factoring $2(\cosh\omega-\cos q_0)$ over the $T$th roots of unity
gives $\prod_{q_0}\lambda(q_0,q')=e^{T\omega}(1-e^{-T\omega})^2$
for $q'\ne0$. For $q'=0$ the product omitting zero is $T^2$.
Put $v_\ell=\prod\ell_i$ and
\[
 e_* = n^3 v_\ell\big(3\log(2\pi^2)-\tfrac92\log(2\pi/b)\big)
                +3\sum_{q'\ne0}\omega(q').
\]
It depends on the spatial lattice and $b$ alone. From the definition
of $L_m$ we get the exact identity
\begin{equation}\label{product}
 e^{Te_*}Z_b(T,n\ell)=
 C_* b^{3/2}v_\ell^{3/2}a^{-9/2} P_{n,\ell}(a)L_m(b).
\end{equation}
The power of $a$ is the product $V^{3/2}T^{-6}$ after removing
$v_\ell^{3/2}$. On the cube $P_{n,\mathbf1}(a)/P(a)\to1$
uniformly for $a\ge a_0$. Indeed $n\omega(2\pi k/n)\ge c|k|$
on centered indices. Truncate the exponentially small tail of the
logarithm and use uniform convergence for the finitely many remaining
terms, first on compact intervals and then at large $a$.

\subsection{Two longer traces}

Choose $0<\kappa<\min(d_0/4,1/20)$ and $B_0=b^{2\kappa}$.
On the cube take $T=\lfloor n B_0\rfloor$ and
$T'=\lfloor T/2\rfloor$. At both times the logarithm of the
right hand side of \eqref{product} is $O(\log b)$ by \eqref{L}.
Positivity gives
\[
 e^{-TE_0}\le Z_b(T,n\mathbf1),\qquad
 \frac{Z_b(T,n\mathbf1)}{Z_b(T',n\mathbf1)}
 \le e^{-(T-T')E_0}.
\]
The two bounds yield
\begin{equation}\label{e0}
 n|E_0-e_*|\le C b^{-2\kappa}\log b.
\end{equation}
Thus \eqref{product} can be normalized by the true lowest energy
with relative error $o(1)$ up to aspect $K b^\kappa$ for every
fixed $K$. Equations \eqref{L} and \eqref{zt} prove
Theorem~\ref{thermal} at integral times. Each vacuum-normalized
trace is nonincreasing. Adjacent integers squeeze the trace at real
time since $a$ changes by at most $1/n$ and the equivalent changes
by a relative $o(1)$ uniformly (use the formula with $a_0/2$).
The minimum of $\W$ here tends to infinity and each deleted level
costs at most one. This proves the full trace assertion.

\subsection{Inversion}

Give each $y=An\delta_j$ mass $1/\W(b,A)$. At every fixed $s\ge1$
the Laplace transform converges to
$C_*s^{-p}P(sA_0)$, where $P(\infty)=1$. Indeed the extended
range just proved applies to $sA$, and the quotient of logarithms
in the normalization tends to one. Expanding the product shows
that this is the transform of the sum over $d\in\D$ of translates
by $A_0d$ of
\[
 \frac{C_*}{\Gamma(p)}\,\mathbf1_{\{y>0\}}y^{p-1}\,dy ,
\]
with the empty occupation alone for $A_0=\infty$. Only finitely
many terms meet a compact interval. Multiply the measures by
$e^{-y}$ and push them to $[0,1]$ by $y\mapsto e^{-y}$. All
polynomial moments, including total mass, converge. Polynomial
approximation gives weak convergence. The limit has no atom at
the endpoints of any finite energy interval, so undoing the tilt
on $[0,x]$ proves \eqref{counting}. The same proof with the
projected traces gives the factor $1/8$.

\section{The first correction under doubling}\label{doubling}

Keep the shape $(a,\ell)$ fixed. First we show that
\begin{equation}\label{diff}
 L_{2m}(b)-L_m(b)=O(n^{-2})+O(b^{-\eta}).
\end{equation}
The two terms on the left are of order $\log b$. The precision in
\eqref{diff} makes their logarithmic difference negligible compared
with the dispersion correction.

\subsection{Folding the determinant}

In \eqref{I}, doubling all four lengths multiplies the two sides of
the ellipsoid constraint by four. Thus $\I_{2m}=\I_m$ exactly.
For the second integral define the periodic function
\[
 G(q)=\sum_{\gamma\in\{0,1\}^4}\log\lambda(q/2+\pi\gamma)
             -\log\lambda(q).
\]
Its continuous value at zero is $-\log4+\sum_{\gamma\ne0}
\log\lambda(\pi\gamma)$. Near zero the nonsmooth term
$\log(4\lambda(q/2)/\lambda(q))$ has derivatives of order $j$
bounded by $C_j|q|^{2-j}$, by the quadratic Taylor term of
$\lambda$ and its fourth-order remainder. Localize this term on
dyadic shells of radius $r$. Each Fourier integral at frequency $k$
is bounded by $Cr^6\min(1,(r|k|)^{-7})$ by seven integrations
by parts along a largest component of $k$. Summing, and including
the smooth part, gives $|\widehat G(k)|\le C(1+|k|)^{-6}$.

Every coarse frequency $q$ has sixteen preimages
$q/2+\pi\gamma$ on the fine grid. Folding both products in $R$ gives
\[
 \log\frac{R_{2m}(s/2)}{4 R_m(s)}
   =-\sum_{q\in\Q_m}\big(G(q+s)-G(q)\big),\qquad s=2\theta/m.
\]
The four comes from the omitted zero at the unshifted frequency.
By absolute Fourier summation the right hand side has modulus at most
\[
 CV|\theta|\sum_{k\in\Z^4\setminus\{0\}} |k|\,|mk|^{-6}
             \le C' n^{-2}|\theta|.
\]
The square of the four cancels the volume change in \eqref{A}.
For fixed shape, Lemma~\ref{shift} bounds the original density by
$C|\theta|^{-4}$. The difference is at most
$Cn^{-2}|\theta|^{-3}$, integrable independently of the inner
boundary. This proves \eqref{diff} by \eqref{exact}. In particular
for $n\le b^{\kappa_1}$ with $2\kappa_1<\eta$,
\begin{equation}\label{logdiff}
 \log L_{2m}(b)-\log L_m(b)=O(n^{-2}/\log b).
\end{equation}

\subsection{The sign}

The expansion of the dispersion relation is
\[
 n\omega(q/n)=|q|-c(q)n^{-2}+O(|q|^5n^{-4}).
\]
The term $\sum q_i^4$ in \eqref{B} comes from the sines, the
term $|q|^4$ from the inverse hyperbolic sine. Consequently
\[
 \log P_{n,\ell}(a)=-6\sum_{k\ne0}\log(1-e^{-a|p_k|})
                        +\frac{B(a,\ell)}{n^2}+O(n^{-4}).
\]
For justification, expand on $|p_k|\le n^{1/4}$, where the error
is bounded by $n^{-4}$ times a summable polynomial in $|p_k|$
times $e^{-c'|p_k|}$. The remaining tails are exponentially small
in $n^{1/4}$ by the linear lower bound on the frequencies.

Take $\kappa_1<\kappa/2$ as well. In \eqref{product} for the cube,
\eqref{e0} makes the vacuum replacement cost $o(n^{-2})$ in the
logarithm. Deleting $g$ terms costs $O_g(b^{-3/2}/\log b)$ by
Theorem~\ref{thermal}. At equal aspect the leading factors cancel,
so \eqref{logdiff} leaves precisely
$B(a,\mathbf1)(n^{-2}-(2n)^{-2})+o(n^{-2})$. This proves
\eqref{tail}.

For $D$, the term linear in $T$ cancels identically. Applying the
same comparison at $a$ and $2a$ proves \eqref{ent}. In the expression
for $J$, every summand is positive since
$(e^x-1)^{-1}>(e^{2x}-1)^{-1}$ for $x>0$. Doubling the four
coordinates successively and permuting them gives the telescoping
identity $\Delta(n)=\sum_{j=0}^3 2^{3-j}D(n,n\ell^{(j)})$ and
hence \eqref{box}.

\subsection{Differentiating at fixed lattice size}

Let $f(u)=\log Z_{ub}(m)$. Since \eqref{A} is independent of $u$,
\eqref{exact}, \eqref{lip} and \eqref{L} imply uniformly for
$1/2\le u\le2$ that
\[
 f(u)-f(1)=-\big(\tfrac92 V-\tfrac32\big)\log u
          +O\left(\frac{|u-1|+b^{-\eta}}{\log b}\right).
\]
The second derivative of $f$ is the variance of $bS$. Bound $f'(1)$
between the two secants of length $b^{-\eta/2}$. With
$4\kappa_1<\eta/2$, their linearization error $O(Vb^{-\eta/2})$
is $o(1/\log b)$. It follows that
\[
 b\partial_b F=-\tfrac92 V+\tfrac32+O(1/\log b).
\]
Taking sixteen copies minus the doubled cube leaves $45/2$.
Differentiation under the compact group integral gives
$\partial_b F(n,n\mathbf1)=-6n^4 e_n$. This proves \eqref{plaq}
and completes Theorem~\ref{strict}.

\paragraph{AI assistance.}
AI tools were used in developing the arguments, checking proofs
and preparing this manuscript.


\begin{thebibliography}{99}
\bibitem{AN}
Y.~Asano and J.~Nishimura, The dynamics of zero modes in lattice
gauge theory: difference between $\SU(2)$ and $\SU(3)$ in 4D,
\emph{JHEP} \textbf{11} (2023), 204.
\doi{10.1007/JHEP11(2023)204}.

\bibitem{AW}
P.~Austing and J.~F.~Wheater, The convergence of Yang--Mills
integrals, \emph{JHEP} \textbf{02} (2001), 028.
\doi{10.1088/1126-6708/2001/02/028}.

\bibitem{BB}
D.~Bhattacharjee, U.~Bhattacharya, J.~M.~Lockwood, T.~Romanov,
I.~J.~Sessford and S.~Singha Roy,
\emph{Proof of the Yang--Mills mass gap on $\R^4$ from two finite tori},
preprint, December 2026,
\href{https://www.alphaxiv.org/abs/2612.proof-yang-mills-mass-gap-r4-two-finite-tori}{alphaXiv, v1}.

\bibitem{Box}
A.~Canli, \emph{BOXNUMBER: Does $P(R)$ stay bounded as $R$ doubles?},
December 2026, \href{https://github.com/arhancanli/yang-mills-mass-gap/blob/f81981ce12f300b2d2bbd07cade68eb933ec13e2/box-number/BOXNUMBER.md}{revision f81981ce}.

\bibitem{Obs}
A.~Canli, \emph{OBSERVABLE}, December 2026,
\href{https://github.com/arhancanli/yang-mills-mass-gap/blob/f81981ce12f300b2d2bbd07cade68eb933ec13e2/one-observable/OBSERVABLE.md}{revision f81981ce}.

\bibitem{Sign}
A.~Canli, \emph{SIGN: Does the smaller torus have the larger mean
plaquette?}, December 2026,
\href{https://github.com/arhancanli/yang-mills-mass-gap/blob/f81981ce12f300b2d2bbd07cade68eb933ec13e2/box-number/sign/SIGN.md}{revision f81981ce}.

\bibitem{Cia}
A.~L.~Ciampolillo, \emph{Low spectrum and spectral gap of the
three-dimensional $\SU(2)$ Wilson transfer matrix with 't Hooft
twist at weak coupling: paper and Lean 4 code}, v1.0.0 (2026).
\doi{10.5281/zenodo.25716252}.

\bibitem{KS}
W.~Krauth and M.~Staudacher, Finite Yang--Mills integrals,
\emph{Phys.\ Lett.\ B} \textbf{435} (1998), 350--355.
\doi{10.1016/S0370-2693(98)00814-4}.

\bibitem{Luscher}
M.~L\"uscher, Some analytic results concerning the mass spectrum
of Yang--Mills gauge theories on a torus, \emph{Nucl.\ Phys.\ B}
\textbf{219} (1983), 233--261.
\doi{10.1016/0550-3213(83)90436-4}.

\bibitem{Pei}
Y.~R.~Pei, \emph{The Yang--Mills mass gap in a small box:
Four-dimensional $\SU(2)$ on $\mathbb T^3\times\R$ at weak coupling},
v1 (2027). \doi{10.5281/zenodo.25884747}.

\bibitem{Perm}
K.~R\'emondi\`ere, \emph{Permutation copies in $\SU(2)$ lattice gauge
theory: a gap uniform in the lattice spacing on small twisted slabs,
and a criterion with one number in four dimensions}, v1.0 (2026).
\doi{10.5281/zenodo.25761635}.

\bibitem{Zeros}
K.~R\'emondi\`ere, \emph{Sparse Fisher zeros, mean plaquettes and
the gap of lattice Yang--Mills theory}, v1.1 (2026).
\doi{10.5281/zenodo.25808759}.

\bibitem{Two}
K.~R\'emondi\`ere, \emph{Two temperatures and a finite number
of low levels on Wilson lattices}, v1.0 (2026).
\doi{10.5281/zenodo.25800472}.

\bibitem{vanBaal}
P.~van Baal, QCD in a finite volume, in M.~Shifman (ed.),
\emph{At the Frontier of Particle Physics: Handbook of QCD},
vol.~2, World Scientific (2001), 683--760.
\doi{10.1142/9789812810458\_0021}.
\end{thebibliography}
\end{document}